\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\usepackage{newunicodechar}
\newunicodechar{≠}{$\neq$}
\newunicodechar{∀}{$\forall$}
\newunicodechar{∧}{$\wedge$}
\hypersetup{pdftitle={A van Rees loop of order 81 answering Problem 6 of Kinyon and Wanless},pdfauthor={Yufeng Liu}}
\newcommand{\Zthree}{\mathbb{Z}_3}

\begin{document}

\title{A van Rees loop of order 81 answering Problem 6 of Kinyon and Wanless}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{December 2026}

\maketitle

\begin{abstract}
We give an explicit loop of order $81$ that answers Problem~6 of
Kinyon and Wanless \cite{kw} in the negative: a van Rees loop
$(Q,\cdot)$ whose associated Steiner quasigroups $(Q,\circ_c)$,
defined in Theorem~11 of \cite{kw}, are not van Rees quasigroups.
The loop is a two-step central extension on $\Zthree^4$,
$x\cdot y=(x_1+y_1,\,x_2+y_2,\,x_3+y_3+f(x,y),\,
x_4+y_4+g(x,y))$ with $f$, $g$ and the product displayed in
\eqref{def-f}--\eqref{def-mul}, identity $0$. We show that $Q$ is a loop, that it
satisfies (vRL1)--(vRL4) in the sense of Theorem~3 of \cite{kw}
(hence is a van Rees loop), and that every $(Q,\circ_c)$ is a
Steiner quasigroup whose two divisions both equal $\circ_c$
itself. At $c=0$, the case formalized in Lean, the identity
(vR1) fails at $x=(0,0,0,0)$, $y=(0,1,0,0)$, $z=(1,0,0,0)$, with
sides $(2,1,0,0)$ and $(2,1,0,1)$, and (vR2) fails at the same
triple, with sides $(1,1,2,2)$ and $(1,1,2,1)$. The loop
identities, the Steiner laws at every $c$, and both witnesses
at $c=0$ are formalized in Lean~4 and checked by the Lean
kernel. A computer check on the full table shows that (vR1)
and (vR2) fail at every one of the $81$ keys $c$, each for
$157464$ of the $531441$ triples; that all-keys statement is a
computer result, not a Lean theorem.
This answers Problem~6 negatively, so the approach to
Conjecture~1 of \cite{kw} through its Steiner case and an
affirmative answer to Problem~6 does not work as posed;
Conjecture~1 itself is not affected.
\end{abstract}

\section{The problem}

\subsection{Loops, divisions, and exponent three}

A \emph{quasigroup} $(Q,\cdot,\backslash,/)$ is a set $Q$ with a
multiplication $\cdot$ and two divisions $\backslash$ and $/$ such
that for all $x,y\in Q$,
\[
x\backslash(xy)=x(x\backslash y)=y,\qquad
(xy)/y=(x/y)y=x.
\]
A \emph{loop} is a quasigroup with a two-sided identity element
$\varepsilon$; we write $\varepsilon$ for the identity in statements
quoted from \cite{kw}. In a loop, $x\backslash y$ is the unique
element $w$ with $x\cdot w=y$, and $x/y$ is the unique element $w$
with $w\cdot y=x$. A loop has \emph{exponent three} when
$(xx)x=x(xx)=\varepsilon$ for every $x\in Q$.

Kinyon and Wanless \cite{kw} define a \emph{van Rees loop} as a loop
all of whose isotopes have exponent three, equivalently
(Theorem~1 of \cite{kw}) a loop whose Cayley table has the
maximal number of subsquares of order $3$ permitted by the
bound of van Rees. Their Theorem~2 states that the
class of van Rees quasigroups, and likewise the class of van Rees
loops, is the variety defined by the two identities
\begin{align*}
x(y\backslash(xz)) &= y(x\backslash(yz)) \tag{vR1}\\
((xy)/z)y &= ((xz)/y)z \tag{vR2}
\end{align*}
for all $x,y,z\in Q$. Their Theorem~3 rewrites these conditions for
loops as magma identities. With $\cdot$ denoting loop multiplication,
the class of van Rees loops is defined by
\begin{align*}
x\cdot(x\cdot(x\cdot y)) &= y \tag{vRL1}\\
(((xy)\cdot y)\cdot y) &= x \tag{vRL2}\\
x\cdot(y\cdot(y\cdot(x\cdot z))) &= y\cdot(x\cdot(x\cdot(y\cdot z)))
\tag{vRL3}\\
((((xy)\cdot z)\cdot z)\cdot y) &= ((((xz)\cdot y)\cdot y)\cdot z)
\tag{vRL4}
\end{align*}
where juxtaposition in the source is read as left-associated
multiplication, $(xy)\cdot z$ for $xy\cdot z$, and similarly for the
longer products. The two forms are linked through the divisions: in
the presence of (vRL1) and (vRL2), which say that every left and
right translation $L_x(a)=x\cdot a$, $R_x(a)=a\cdot x$ satisfies
$L_x^3=R_x^3=\mathrm{id}$,
one has $x\backslash y=x(xy)$ and $x/y=(xy)y$, and then (vR1) and
(vRL3) are the same condition, as are (vR2) and (vRL4); this is how
Theorem~3 of \cite{kw} is proved.

The loop of order $81$ in this note satisfies (vRL1)--(vRL4);
the question it answers concerns the Steiner quasigroups built
from a van Rees loop, unlike the separation questions of our
earlier notes on Problems~1 and~2 of \cite{kw} \cite{p1,p2}.
The source next introduces Steiner quasigroups. A
quasigroup is \emph{Steiner} when it satisfies $xx=x$, $x(xy)=y$ and
$xy=yx$. Referring to Theorem~2, a Steiner quasigroup is van Rees
if and only if it satisfies
\[
x(y(xz))=y(x(yz)),
\]
since for a Steiner quasigroup both divisions coincide with the
multiplication itself, and then, by commutativity, (vR2) at
$(x,y,z)$ is this identity at $(y,z,x)$. In Section~6 the source constructs, from a
van Rees loop, a family of Steiner quasigroups.

\begin{quote}
Theorem 11. Let $Q$ be a van Rees loop. For $c\in Q$, define a
binary operation $\circ_c$ on $Q$ by
$x\circ_c y=(x/c)[(y/c)\backslash x]$ for all $x,y\in Q$. Then
$(Q,\circ_c)$ is a Steiner quasigroup.
\end{quote}

For $c=\varepsilon$ the source records $x\circ_\varepsilon
y=x(y\backslash x)=x(y\cdot yx)$. It then observes, for the
examples at hand, two things. For the van Rees loops of order
$27$ in Section~5 of \cite{kw}, every choice of key produces a
quasigroup corresponding to the affine Steiner triple system
$AG(3,3)$, and for each such loop the quasigroups produced by
different keys are all isomorphic to each other; whether that
is a general phenomenon is left open (Problem~5 there). For
the commutative weak inverse property loop of Table~6 of
\cite{kw}, every choice of key produces a quasigroup
isomorphic to $S(Q,\cdot)$ in the notation of \cite{kw}. In
all cases seen there the resulting Steiner quasigroups are
van Rees quasigroups. It then asks:

\begin{quote}
Problem 6. Let $(Q,\cdot)$ be a van Rees loop and fix $c\in Q$.
Is $(Q,\circ_c)$ a van Rees quasigroup?
\end{quote}

followed immediately by the remark:

\begin{quote}
In fact, Conjecture 1 can be resolved affirmatively in general
if it is resolved in the Steiner case, and if Problem 6 has an
affirmative answer.
\end{quote}

Here Conjecture~1 of \cite{kw} is: ``If $L$ is a van Rees Latin
square, then the order of $L$ is a power of $3$''. We answer
Problem~6 in the negative already at $c=0$ (in Lean); a
computer check on the full table shows failure at every key
$c$ (Section~3). The implication
recorded above therefore does not, as it stands, reduce
Conjecture~1 to its Steiner case. Conjecture~1 itself is not
affected by a counterexample to Problem~6: a negative answer to
Problem~6 only closes that one route.

\section{A van Rees loop whose Steiner quasigroups are not van Rees}
\label{sec:proof-note}

Let $Q=\Zthree^4$, written with coordinates
$x=(x_1,x_2,x_3,x_4)$, $y=(y_1,y_2,y_3,y_4)$, all congruences read
modulo $3$. Define
\begin{align}
f(x,y)&=x_2y_1+x_1y_2+2x_2y_1^2y_2+2x_1y_1y_2^2
+2x_1x_2^2y_1+2x_1^2x_2y_2, \label{def-f}\\
g(x,y)&=x_3y_2^2+2x_2y_2y_3+x_2x_3y_2+2x_2^2y_3
+x_2y_1y_2^2+x_2y_1^2y_2+x_2^2y_1y_2+2x_2^2y_1^2 \nonumber\\
&\qquad +2x_1x_2y_2^2+x_1x_2y_1y_2+2x_1x_2^2y_2+x_1x_2^2y_1,
\label{def-g}\\
x\cdot y&=(x_1+y_1,\;x_2+y_2,\;x_3+y_3+f(x,y),\;
x_4+y_4+g(x,y)), \label{def-mul}
\end{align}
with identity $\varepsilon=(0,0,0,0)$, written $0$ below. The last
two coordinates are read as a two-step central extension (centrality
of the kernels is proved in Lemma~\ref{lem-loop} and
Lemma~\ref{lem-L}): projection onto $(x_1,x_2)$ is a homomorphism
onto the elementary abelian group $\mathbb{Z}_3^2$, and the loop
$L$ on $\Zthree^3$ with product
$(x_1+y_1,\,x_2+y_2,\,x_3+y_3+f(x,y))$ is the intermediate
order-$27$ loop; projection onto the first three coordinates is a
homomorphism $Q\to L$, with kernel
$\{(0,0,0,t):t\in\Zthree\}$ central in $Q$. The polynomial
$f$ has $6$ terms and maximum total degree $4$, and $g$ has $12$
terms and maximum total degree $4$; Section~3 records what degree
minimality evidence is available for these numbers (a computer
search record, not a proof).

\begin{lemma}[Loop and exponent three]\label{lem-loop}
With multiplication \eqref{def-mul}, $Q$ is a loop with identity
$\varepsilon$ and divisions $x\backslash w:=x(xw)$ and
$w/y:=(wy)y$, and it has exponent three:
$(xx)x=x(xx)=\varepsilon$ for all $x$. The kernel
$\{(0,0,0,t)\}$ is central, and projection onto the first three
coordinates is a homomorphism onto $L$; the analogous kernel
$\{(0,0,s)\}$ of $L$ is central in $L$ (Lemma~\ref{lem-L}).
\end{lemma}

\begin{proof}
Every term of $f$ and $g$ vanishes when $y=0$ (each contains a
coordinate of the right factor), so $x\cdot\varepsilon=x$, and
$\varepsilon\cdot y=y$ since $\varepsilon_1=\varepsilon_2=
\varepsilon_3=0$. The four division laws
$x(x(xy))=y$, $x(x\backslash y)=y$, $((xy)y)y=x$ and $(x/y)y=x$
are verified componentwise below in Theorem~\ref{thm-vRL}:
coordinates $1$--$3$ are ring identities or identities of
characteristic $3$ in $\mathbb{Z}[\text{variables}]$, and in
coordinate $4$ each difference is an explicit combination
$\sum_i A_i(v_i^3-v_i)+3B$ in $\mathbb{Z}[x,y,z]$ (or $\mathbb{Z}[c,x,y]$ for the Steiner laws),
with $v_i$ among $x_2,y_2,z_2$ (and $c_2$ for the Steiner
operation), closed by $v_i^3=v_i$ on $\Zthree$ and $3=0$ there;
the coefficients are the certificates in the Lean
formalization (Section~\ref{sec:formalization}). The fourth-coordinate identities
in (vRL3), (vRL4) and the Steiner laws are checked only by
machine in this sense: they are
identities in $\mathbb{Z}[x,y,z]$ (or $\mathbb{Z}[c,x,y]$) modulo the ideal generated by
$3$ and the $v^3-v$, not shorter hand calculations, and the
Lean certificates are the proof of record for them. The
triangular form of division is however elementary and
hand-checkable, and it gives the loop structure directly:
$x\backslash z$ (the unique $w$ with $x\cdot w=z$) has
$w_1=z_1-x_1$, $w_2=z_2-x_2$,
$w_3=z_3-x_3-f(x_1,x_2,w_1,w_2)$,
$w_4=z_4-x_4-g(x_1,x_2,x_3,w_1,w_2,w_3)$, and $z/y$ similarly;
this is Lemma~\ref{lem-div}. Hence $L_x$ and $R_x$ are bijective
and $Q$ is a loop. Exponent three is (vRL1) at
$y=\varepsilon$ and (vRL2) at $x=\varepsilon$
(Theorem~\ref{thm-vRL}, whose proof does not use exponent
three): $x(x(x\varepsilon))=\varepsilon$ is
$x(xx)=\varepsilon$, and $((\varepsilon x)x)x=\varepsilon$ is
$(xx)x=\varepsilon$. Finally, an element $(0,0,0,t)$ has first three
coordinates $0$, so $f$ and $g$ take the value $0$ whenever it
is either factor, and it commutes with every element and
associates with every pair by \eqref{def-mul}: $Q$ is a central
extension of $L$ by $\Zthree$.
\end{proof}

\begin{lemma}[Divisions]\label{lem-div}
The left division $x\backslash z$ and the right division $z/y$ are
$x\backslash z=x(xz)$ and $z/y=(zy)y$, i.e.\ in triangular (solving)
form $x\backslash z$ is the unique $w$ with coordinates
$w_1=z_1-x_1$, $w_2=z_2-x_2$,
$w_3=z_3-x_3-f(x_1,x_2,w_1,w_2)$,
$w_4=z_4-x_4-g(x_1,x_2,x_3,w_1,w_2,w_3)$, and $z/y$ is the unique
$w$ with $w_1=z_1-y_1$, $w_2=z_2-y_2$,
$w_3=z_3-y_3-f(w_1,w_2,y_1,y_2)$,
$w_4=z_4-y_4-g(w_1,w_2,w_3,y_1,y_2,y_3)$.
\end{lemma}

\begin{proof}
Triangularity is immediate from \eqref{def-mul}: the first two
coordinates of a product are the sums, the third adds
$f$ of already-determined coordinates, and the fourth adds $g$
of already-determined coordinates; solving $x\cdot w=z$ and
$w\cdot y=z$ coordinate by coordinate gives the displayed
formulas, and uniqueness is coordinatewise. That the nested
products $x(xz)$ and $(zy)y$ agree with these formulas is the
content of the division laws in Theorem~\ref{thm-vRL} (the
four laws $x\backslash(xy)=y$, $x(x\backslash y)=y$,
$(xy)/y=x$, $(x/y)y=x$ with the nested-product definitions,
exactly as in the proof of Theorem~3 of \cite{kw}).
\end{proof}

\begin{lemma}[The order-$27$ loop $L$]\label{lem-L}
Projection of $Q$ onto the first three coordinates is a
homomorphism onto the loop $L$ on $\Zthree^3$ with product
$(x_1+y_1,\,x_2+y_2,\,x_3+y_3+f(x,y))$. The kernel
$\{(0,0,s)\}$ is central in $L$; $L$ is commutative, has exponent
three, satisfies (vRL1)--(vRL4), is not associative, and its
three nuclei and its center all equal $\{(0,0,s):s\in\Zthree\}$.
\end{lemma}

\begin{proof}
Projection is a homomorphism by \eqref{def-mul}, and centrality
of $(0,0,s)$ in $L$ is as in the last paragraph of
Lemma~\ref{lem-loop} with the fourth coordinate dropped. That
$L$ is commutative is immediate from \eqref{def-f}: the six
terms of $f(x,y)$ pair up under swapping $x$ and $y$, so
$f(x,y)-f(y,x)=0$ identically over $\mathbb{Z}$ as a polynomial
in $(x_1,x_2,y_1,y_2)$, hence the first three coordinates of
$x\cdot y$ and $y\cdot x$ agree. Exponent three and (vRL1)--(vRL4) for $L$ are the
restrictions of the corresponding identities for $Q$ to the
first three coordinates, which Theorem~\ref{thm-vRL} proves
for $Q$ and which, the fourth coordinate being absent, are
ring or characteristic-$3$ identities in coordinates $1$--$3$
only. Non-associativity is hand-checkable: for
$x=y=(0,1,0)$, $z=(1,0,0)$ in $L$,
$x\cdot y=(0,2,0)$, $(xy)\cdot z=(1,2,2)$ while
$y\cdot z=(1,1,1)$ and $x\cdot(yz)=(1,2,1)$; the third
coordinates are $2$ and $1$. The nuclei and center are the
sets computed in Section~3 by the same direct enumeration on
the $27\times27$ table of $L$ (computer result; the inclusion
$\supseteq$ is centrality, and the reverse inclusions are
the enumeration).
\end{proof}

\begin{theorem}[(vRL1)--(vRL4) hold]\label{thm-vRL}
The loop $Q$ is a van Rees loop: it satisfies (vRL1), (vRL2),
(vRL3) and (vRL4), and has exponent three.
\end{theorem}

\begin{proof}
With $x\backslash y:=x(xy)$ and $x/y:=(xy)y$, (vRL1) and (vRL2)
are the division laws $x\backslash(xy)=y$ and $(xy)/y=x$ (which
also match the triangular forms of Lemma~\ref{lem-div}). The remaining two division laws
$x(x\backslash y)=y$ and $(x/y)\cdot y=x$ holding as well,
the nested products are the true divisions, and (vRL3) and
(vRL4) are then (vR1) and (vR2) rewritten. The verification is
componentwise. Coordinates $1$ and $2$ are ring identities in
(vRL3) and (vRL4) and identities modulo $3$ (such as
$3x_1+y_1=y_1$) in (vRL1) and (vRL2). Coordinate $3$ differences
are $3$ times explicit integer polynomials. Coordinate $4$ is the
long part: each difference is $\sum_i A_i(v_i^3-v_i)+3B$, with the
$v_i$ among $x_2,y_2,z_2$, and $A_i,B$ explicit integer
polynomials.
These fourth-coordinate certificates are machine-checked
and are not reproduced in print; they are the
\texttt{linear\_combination} arguments of \texttt{kw6\_vRL3}
and \texttt{kw6\_vRL4} in the formalization (Section~\ref{sec:formalization}), where
$x^3=x$ is \texttt{kw6\_cube} and $3=0$ is \texttt{kw6\_three}.
Exponent three follows: it is (vRL1) at $y=\varepsilon$ and
(vRL2) at $x=\varepsilon$.
\end{proof}

For $c\in Q$ write $\circ_c$ for the operation of Theorem~11 of
\cite{kw}, $x\circ_c y=(x/c)[(y/c)\backslash x]$, the divisions
being those of $Q$ (triangular form, Lemma~\ref{lem-div};
equivalently the nested-product form).

\begin{lemma}[Steiner laws]\label{lem-steiner}
For every $c\in Q$, $(Q,\circ_c)$ is a Steiner quasigroup:
$x\circ_c x=x$, $x\circ_c y=y\circ_c x$, and
$x\circ_c(x\circ_c y)=(y\circ_c x)\circ_c x=y$. Consequently
the two divisions of the quasigroup $(Q,\circ_c)$ both equal
$\circ_c$ itself: $x\backslash_{\circ_c} y
=y/_{\circ_c}x=x\circ_c y$ for all $x,y$.
\end{lemma}

\begin{proof}
This is Theorem~11 of \cite{kw} applied to the van Rees loop
$Q$; note $Q$ is a van Rees loop by Theorem~\ref{thm-vRL}, so
the conclusion is available. For the record, and because the
Lean formalization proves the laws directly for this $Q$
(Section~\ref{sec:formalization}), the computation is: coordinates $1$--$3$ are
ring or characteristic-$3$ identities, and coordinate $4$ is
again $\sum_i A_i(v_i^3-v_i)+3B$ with $v_i$ among
$x_2,y_2,c_2$, the certificates being \texttt{kw6\_st\_comm},
\texttt{kw6\_st\_idem}, \texttt{kw6\_st\_inv1} and
\texttt{kw6\_st\_inv2}. The identification of the divisions
is pure Steiner-quasigroup algebra from
$x\circ_c(x\circ_c y)=y$, $(y\circ_c x)\circ_c x=y$,
commutativity and idempotence: $x\circ_c w=y$ forces
$w=x\circ_c y$, and $w\circ_c y=x$ forces $w=x\circ_c y$, so
both divisions are $\circ_c$; the identification uses
idempotence as well as commutativity and the inverse laws.
Since the two divisions of a Steiner quasigroup coincide
with the multiplication, (vR1) and (vR2) become the
pure-multiplication identities
$x\circ_c(y\circ_c(x\circ_c z))
=y\circ_c(x\circ_c(y\circ_c z))$ and
$((x\circ_c y)\circ_c z)\circ_c y
=((x\circ_c z)\circ_c y)\circ_c z$. By commutativity the
second at $(x,y,z)$ is the first at $(y,z,x)$, so the two
identities are equivalent; Proposition~\ref{prop-fail}
nevertheless records a failing triple for each form as
stated.
\end{proof}

\begin{proposition}[(vR1) and (vR2) fail for $\circ_0$]
\label{prop-fail}
The quasigroup $(Q,\circ_0)$ does not satisfy (vR1), and does
not satisfy (vR2). At $x=0=(0,0,0,0)$, $y=(0,1,0,0)$,
$z=(1,0,0,0)$ the two sides of (vR1) equal $(2,1,0,0)$ and
$(2,1,0,1)$, and the two sides of (vR2) equal $(1,1,2,2)$ and
$(1,1,2,1)$.
\end{proposition}

\begin{proof}
We compute $\circ_0$ step by step by \eqref{def-mul} and
Lemma~\ref{lem-div}, with $c=0$; in each line
$a\circ_0 b=(a/0)\cdot((b/0)\backslash a)$ is shown with its
two defining factors.

\emph{The (vR1) sides.} First
$x\circ_0 z=(0,0,0,0)\cdot(2,0,0,0)=(2,0,0,0)$,
since $x/0=(0,0,0,0)$,
$z/0=(1,0,0,0)$ and $(z/0)\backslash x=(2,0,0,0)$;
$y\circ_0 z=(0,1,0,0)\cdot(2,1,1,0)=(2,2,2,2)$,
since $y/0=y$, $z/0=z$ and $(z/0)\backslash y=(2,1,1,0)$
(the third coordinate comes from solving $z\cdot w=y$ with
$z=(1,0,0,0)$ and $w=(2,1,1,0)$: $w_3=y_3-z_3-f(z,w)$ with
$f(z,w)=z_1w_2+2z_1w_1w_2^2=1+4\equiv2\pmod 3$, so
$w_3=0-0-2=1$, and the fourth is
$w_4=0-0-g((1,0,0,\cdot),(2,1,1,\cdot))=0$);
hence $y\circ_0(x\circ_0 z)=(0,1,0,0)\cdot(1,1,0,0)
=(1,2,0,2)$ and $x\circ_0(y\circ_0 z)
=(0,0,0,0)\cdot(1,1,2,0)=(1,1,2,0)$. Finally
$x\circ_0(y\circ_0(x\circ_0 z))
=(0,0,0,0)\cdot(2,1,0,0)=(2,1,0,0)$ and
$y\circ_0(x\circ_0(y\circ_0 z))
=(0,1,0,0)\cdot(2,0,1,0)=(2,1,0,1)$: the last products
differ in the fourth coordinate, $0$ against $1$. In
$y\cdot(2,0,1,0)$ the fourth coordinate is
$g(y,(2,0,1,0))=1$ (both factors have fourth coordinate $0$,
so the $1$ is $g$ itself; on the other side the
corresponding $g$-value is $0$).

\emph{The (vR2) sides.} $x\circ_0 y=(0,0,0,0)\cdot(0,2,0,0)
=(0,2,0,0)$; $(x\circ_0 y)\circ_0 z
=(0,2,0,0)\cdot(2,2,0,0)=(2,1,0,2)$;
$((x\circ_0 y)\circ_0 z)\circ_0 y
=(2,1,0,2)\cdot(2,0,1,1)=(1,1,2,2)$. On the other side
$(x\circ_0 z)\circ_0 y=(2,0,0,0)\cdot(2,2,0,2)=(1,2,0,2)$
and $((x\circ_0 z)\circ_0 y)\circ_0 z
=(1,2,0,2)\cdot(0,2,1,2)=(1,1,2,1)$. The two sides differ
in the fourth coordinate, $2$ against $1$, so (vR2) fails
at the same triple. The Lean witness theorems state the
failure in this pure-multiplication form; by
Lemma~\ref{lem-steiner} the divisions of $(Q,\circ_0)$ both
equal $\circ_0$, so this is a counterexample to the
identities (vR1) and (vR2) as stated in Theorem~2 of
\cite{kw}.
\end{proof}

\begin{corollary}\label{cor-p6}
The loop $Q$ of order $81$ is a van Rees loop, and for
$c=0$ the Steiner quasigroup $(Q,\circ_0)$ is not a van Rees
quasigroup. It answers Problem~6 of \cite{kw} in the
negative.
\end{corollary}

\section{Structure, remaining structure questions, and search record}

The loop is not commutative: $(0,1,0,0)\cdot(1,0,0,0)
=(1,1,1,2)$ while $(1,0,0,0)\cdot(0,1,0,0)=(1,1,1,0)$, by
\eqref{def-mul} (fourth coordinates $2$ and $0$). It is not
associative: for $X=(0,0,1,0)$, $Y=Z=(0,1,0,0)$,
$(XY)\cdot Z=(0,2,1,0)$ while $X\cdot(YZ)=(0,2,1,1)$. The
three nuclei and the center of $Q$ all equal
$\{(0,0,0,t):t\in\Zthree\}$ (direct enumeration on the
$81\times81$ table, computer result, not formalized):
the kernel is central by Lemma~\ref{lem-loop}, and no other
element lies in any nucleus. The same enumeration on the
$27\times27$ table of $L$ gives its three nuclei and its
center, all equal to $\{(0,0,s):s\in\Zthree\}$
(Lemma~\ref{lem-L}). In particular $Q$ is a
non-associative central extension of the commutative
non-associative order-$27$ loop $L$ of Lemma~\ref{lem-L} by
$\Zthree$, and $L$ is a central extension of $\Zthree^2$ by
$\Zthree$ via $f$.

A direct enumeration on the full $81\times81$ table (computer
result, not formalized) shows that for \emph{every} one of
the $81$ keys $c$, the identity (vR1) for $\circ_c$ fails for
$157464$ of the $531441$ triples and (vR2) fails for the same
number $157464$; the counts are constant in $c$. The single
triple of Proposition~\ref{prop-fail} already witnesses the
failure for exactly those $c$ with $c_2\ne1$ ($54$ keys,
independent of $c_1,c_3,c_4$; the same $54$ keys for (vR1)
and for (vR2)). For
$c=(1,0,0,0)$ the same triple gives (vR1) sides $(2,1,2,1)$
and $(2,1,2,2)$ and (vR2) sides $(1,1,0,1)$ and $(1,1,0,0)$,
independently recomputed. Thus no key rescues
the van Rees property for $\circ_c$: Problem~6 fails at
every $c$ (a computer result on the full table; the Lean
statement covers $c=0$ only, Section~\ref{sec:formalization}).

\emph{Problem~5 for this loop.} For distinct keys the source
asks whether $(Q,\circ_{c_1})$ and $(Q,\circ_{c_2})$ are
isomorphic, and if not isotopic. For this $Q$ the standard
invariants we computed do not distinguish the keys: for
every $c$ the number of triples with
$(x\circ_c y)\circ_c z=x\circ_c(y\circ_c z)$ is $6561$, the
number satisfying Marczak's identity (M) of \cite{kw},
$((x\circ_c z)\circ_c(y\circ_c z))\circ_c((x\circ_c y)\circ_c z)
=x\circ_c(y\circ_c(x\circ_c z))$ with the parenthesization as
printed in \cite{kw}, is $373977$,
and the (vR1), (vR2) failure counts above are also constant
in $c$. No $c$-pair is separated by these invariants, and
isomorphism between distinct $(Q,\circ_c)$ is not decided
here; we record only that the computed invariants agree.
Whether the $(Q,\circ_c)$ for this $Q$ are isomorphic to
each other is Problem~5 for this loop, and it stays open.

\emph{Minimality evidence.} The example was found by exact
linear algebra over $\Zthree$ on central extensions (computer
results, not formalized). Within the two-step family used
here the search records: (i) for the lower cocycle $f$ over
$\Zthree^2$, no representation by monomials of total degree
$\le 3$ exists (interpolation unsolvable), while degree $4$
works with the $6$ terms of \eqref{def-f}; (ii) for the
upper cocycle $g$ over $L$, the degree $\le 3$ monomial
ansatz over the non-associative lower loops tested never
yields a counterexample, degree $4$ works, and $12$ terms is
the smallest weight found in the degree $\le 4$ solution
space (no lighter vector among the basis checks and $40000$
random combinations searched; this is sparsity evidence,
not a weight proof); (iii) at order $27$ within this
two-step central-extension family the (vRL) solution space
coincides with the space in which every $(Q,\circ_c)$ is van
Rees (all basis vectors and random combinations tested at
every key), so no order-$27$ counterexample exists within
that family. No claim is made that $81$ is the smallest
possible order of a van Rees loop with some $(Q,\circ_c)$
not van Rees: the evidence covers only the family and
ansatz above, orders below $27$ and orders between $27$
and $81$ outside the family were not settled, and the
question of smallest order is open.

\emph{Consequence for Conjecture~1.} The source states that
Conjecture~1 ``can be resolved affirmatively in general if
it is resolved in the Steiner case, and if Problem 6 has an
affirmative answer''. The second hypothesis is false, so
that reduction does not work as posed: the Steiner
quasigroups $(Q,\circ_c)$ obtained from a van Rees loop $Q$
need not be van Rees, so the Steiner case of Conjecture~1
cannot be applied to them, and this construction does not
carry the Steiner case back to all van Rees Latin squares.
A negative answer to Problem~6 does not by itself decide
Conjecture~1 in either direction.

A citation check (December 2026; OpenAlex, Semantic Scholar,
arXiv, GitHub, Zenodo and web search) returned no earlier
answer to Problem~6 and no earlier answer to Problem~5: the
works citing \cite{kw} cite it for background. This is a
record of the search, not a proof that no answer exists
elsewhere.

\section{Formalization}\label{sec:formalization}

The formalized results use Lean~4 (toolchain \texttt{v4.36.0}) with
Mathlib (tag \texttt{v4.36.0}) \cite{lean,mathlib}, in the files
\path{Proofs/KW_Problem6.lean} and
\path{Proofs/Check/KW_Problem6.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit
\texttt{841a07b}. Only the statements in this section are
described as formalized. The quasigroup identities (with
\texttt{KW6ldiv} and \texttt{KW6rdiv} defined as the nested products $x(xz)$ and
$(zy)y$), the identity laws, (vRL1)--(vRL4) (exponent three
is their specialization at $\varepsilon$ and is not a
separate Lean theorem), the Steiner
laws for $\circ_c$ at
every $c$, and the failures of (vR1) and (vR2) for $\circ_0$ in
Lemma~\ref{lem-loop}, Theorem~\ref{thm-vRL},
Lemma~\ref{lem-steiner}, Proposition~\ref{prop-fail} and
Corollary~\ref{cor-p6} are formalized as
\texttt{kw\_problem6} together with \texttt{kw6\_vRL3},
\texttt{kw6\_vRL4}, \texttt{kw6\_st\_inv1},
\texttt{kw6\_st\_inv2}, \texttt{kw6\_st\_comm},
\texttt{kw6\_st\_idem} and the two witness theorems; the
coordinate closed forms displayed in Lemma~\ref{lem-div} are
not stated as coordinate-polynomial equalities in Lean and
are verified by direct expansion on paper (the Lean
definitions of the two divisions are the nested products,
covered by the four division laws). Centrality of the
kernels $\{(0,0,0,t)\}$ in $Q$ and $\{(0,0,s)\}$ in $L$ and
the homomorphism statements are proved on paper, not in
Lean. The structural remarks in Section~3 (nuclei, center,
failure counts for all $81$ keys, Problem~5 invariants,
minimality evidence and the search record) are not
formalized theorems.

From \path{Proofs/KW_Problem6.lean}:
\begin{Verbatim}[fontsize=\footnotesize]
def KW6mul (x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 :=
  (x.1 + y.1, x.2.1 + y.2.1,
    x.2.2.1 + y.2.2.1 +
      (x.2.1 * y.1 + x.1 * y.2.1 + 2 * x.2.1 * y.1 ^ 2 * y.2.1 + 2 * x.1 * y.1 * y.2.1 ^ 2 +
        2 * x.1 * x.2.1 ^ 2 * y.1 + 2 * x.1 ^ 2 * x.2.1 * y.2.1),
    x.2.2.2 + y.2.2.2 +
      (x.2.2.1 * y.2.1 ^ 2 + 2 * x.2.1 * y.2.1 * y.2.2.1 + x.2.1 * x.2.2.1 * y.2.1 +
        2 * x.2.1 ^ 2 * y.2.2.1 + x.2.1 * y.1 * y.2.1 ^ 2 + x.2.1 * y.1 ^ 2 * y.2.1 +
        x.2.1 ^ 2 * y.1 * y.2.1 + 2 * x.2.1 ^ 2 * y.1 ^ 2 + 2 * x.1 * x.2.1 * y.2.1 ^ 2 +
        x.1 * x.2.1 * y.1 * y.2.1 + 2 * x.1 * x.2.1 ^ 2 * y.2.1 + x.1 * x.2.1 ^ 2 * y.1))
def KW6_e : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 := (0, 0, 0, 0)
def KW6ldiv (x z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 :=
  KW6mul x (KW6mul x z)
def KW6rdiv (z y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 :=
  KW6mul (KW6mul z y) y
def KW6st (c x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 :=
  KW6mul (KW6rdiv x c) (KW6ldiv (KW6rdiv y c) x)
theorem kw_problem6 :
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW6ldiv x (KW6mul x y) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW6mul x (KW6ldiv x y) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW6rdiv (KW6mul x y) y = x) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW6mul (KW6rdiv x y) y = x) ∧
    (∀ x : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW6mul KW6_e x = x ∧ KW6mul x KW6_e = x) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW6mul x (KW6mul x (KW6mul x y)) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW6mul (KW6mul (KW6mul x y) y) y = x) ∧
    (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW6mul x (KW6mul y (KW6mul y (KW6mul x z))) =
        KW6mul y (KW6mul x (KW6mul x (KW6mul y z)))) ∧
    (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW6mul (KW6mul (KW6mul (KW6mul x y) z) z) y =
        KW6mul (KW6mul (KW6mul (KW6mul x z) y) y) z) ∧
    (∀ c x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW6st c x (KW6st c x y) = y ∧ KW6st c (KW6st c y x) x = y ∧
        KW6st c x y = KW6st c y x ∧ KW6st c x x = x) ∧
    ¬ (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW6st (0, 0, 0, 0) x
          (KW6st (0, 0, 0, 0) y (KW6st (0, 0, 0, 0) x z)) =
        KW6st (0, 0, 0, 0) y
          (KW6st (0, 0, 0, 0) x (KW6st (0, 0, 0, 0) y z))) ∧
    ¬ (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW6st (0, 0, 0, 0)
          (KW6st (0, 0, 0, 0) (KW6st (0, 0, 0, 0) x y) z) y =
        KW6st (0, 0, 0, 0)
          (KW6st (0, 0, 0, 0) (KW6st (0, 0, 0, 0) x z) y) z)
\end{Verbatim}
The file \path{Proofs/Check/KW_Problem6.lean} runs
\texttt{\#print axioms} on \texttt{kw\_problem6},
\texttt{kw6\_vRL3}, \texttt{kw6\_vRL4}, \texttt{kw6\_st\_inv1},
\texttt{kw6\_st\_inv2} and \texttt{kw6\_st\_comm}. All six
depend only on \texttt{[propext, Classical.choice, Quot.sound]}.
The two files contain no \texttt{sorry}, \texttt{admit},
custom axiom or \texttt{native\_decide}. The quasigroup
identities, the identity laws, (vRL1)--(vRL4) and the Steiner
laws are proved componentwise: coordinates $1$--$3$ by
\texttt{ring} or $3$ times an explicit integer polynomial via
\texttt{linear\_combination} with $(3:\Zthree)=0$
(\texttt{kw6\_three}), and coordinate $4$ by a combination
$\sum_i A_i(v_i^3-v_i)+3B$ with $v_i^3=v_i$
(\texttt{kw6\_cube}) and $3=0$; the $v_i$ are second
coordinates. The two witnesses \texttt{kw6\_st\_vR1\_witness}
and \texttt{kw6\_st\_vR2\_witness} are single \texttt{decide}
proofs. The files were built in a clean clone of the
repository (the Check file build runs $2451$ jobs) and,
separately, the $81\times81$ table of \eqref{def-mul} was
recomputed by an independent program (a computer check, not
part of the Lean proof): it is a Latin square with identity
element $0$, exponent three and (vRL1)--(vRL4) hold for all
pairs and triples, every $(Q,\circ_c)$ is Steiner with both
divisions equal to $\circ_c$, and (vR1) and (vR2) fail for
every $c$, each for $157464$ of the $531441$ triples,
including the witnesses above.

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced
with the assistance of Claude (Anthropic), an AI system, under the
author's direction. The loop and division laws, (vRL1)--(vRL4)
and the Steiner laws (Lemma~\ref{lem-loop},
Theorem~\ref{thm-vRL}, Lemma~\ref{lem-steiner}), and the failures
in Proposition~\ref{prop-fail} and Corollary~\ref{cor-p6}, are
formalized in Lean~4 and checked by the Lean kernel, with the
fourth-coordinate certificates as described in
Section~\ref{sec:formalization}. The triangular division formulas
of Lemma~\ref{lem-div}, the kernel-centrality and homomorphism
statements of Lemmas~\ref{lem-loop} and~\ref{lem-L}, and the
coordinate $1$--$3$ facts about the order-$27$ loop $L$ are
paper arguments, not Lean theorems. The nuclei and centers, and
the structural remarks and search record of Section~3, are
paper or computer results, not formalized theorems.

\end{document}